\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[a4paper,left=28mm,right=28mm,top=25.5mm,bottom=26mm,
            headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{microtype,booktabs,xcolor,fancyhdr,enumitem}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143547}
\definecolor{accent}{HTML}{155958}
\newcommand{\paperauthor}{Luca Pezzullo}
\newcommand{\paperaffiliation}{University of Padova, Italy}
\newcommand{\paperemail}{luca.pezzullo@unipd.it}
\newcommand{\paperdate}{18 December 2026}
\date{\paperdate}
\author{\paperauthor\\\paperaffiliation\\\href{mailto:\paperemail}{\paperemail}}
\hypersetup{pdfauthor={\paperauthor},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,
  pdftitle={Binary measurements of blockwise linear forms},
  pdfsubject={Subset sums, binary matrix factorization and detection of sparse outputs},
  pdfkeywords={Subset sums, binary matrix factorization, polynomial rank bounds, sign variation},
  pdflang={en-GB},pdfdisplaydoctitle=true}
\setlist[enumerate]{leftmargin=1.65em,itemsep=.25em,topsep=.35em}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\var}{\operatorname{var}}
\newcommand{\bm}{b_2}
\newcommand{\rp}{r_+}
\newcommand{\rmn}{r_-}
\title{Binary measurements of blockwise linear forms}
\begin{document}
\renewcommand{\refname}{References}
\renewcommand{\figurename}{Figure}
\renewcommand{\proofname}{Proof}
\thispagestyle{plain}
\begingroup\centering
  {\fontsize{18.1}{21.6}\selectfont\bfseries Binary measurements of\\blockwise linear forms\par}
  \vspace{.52em}
  {\large\paperauthor\par}
  \vspace{.18em}
  {\small\textit{\paperaffiliation}\enspace\textperiodcentered\enspace
    \href{mailto:\paperemail}{\paperemail}\par}
  \vspace{.36em}
  {\small\paperdate\par}
\endgroup
\begin{quotation}\small

\noindent\textit{Preface on the use of AI.}\enspace This work was developed with extensive use of
OpenAI ChatGPT (Sol 5.6, Sol 6.2, Astra 6.2 and Astra 6.3). The models contributed to the mathematical constructions, the development and internal checking of the proofs, the implementation and testing of the accompanying programs, and the drafting, translation and revision of the manuscript.
\par\medskip
\noindent\textbf{Abstract.}\enspace A binary measurement returns the sum of a chosen subset of real inputs. We ask how many such measurements determine all $N$ forms $x_i+2y_i$ on disjoint pairs. The minimum is $N+(6N)^{1/3}+O(1)$. Two integer bounds differ by at most two for every $N$. The lower bound uses cubic interpolation modulo a residual column space. A construction using pairs, triples and a cyclic family of repeated indices matches its leading term. A finite reduction and exhaustive computations determine the exact minimum through fourteen pairs. For nonzero blocks with integer weights bounded in magnitude by $H$, we distinguish zero output from every nonzero output supported on at most $s$ blocks using $s+O_H(N/\log(2N))$ measurements, uniformly in $s$. We give applications to sign variation and triangular transfer maps.
\end{quotation}

\section{Subset sums and weighted outputs}
Suppose we need $x_i+2y_i$ for each of $N$ pairs of unknown real numbers. One reading returns the sum of any subset of the $2N$ numbers, with exact real arithmetic. A number may be used again in a later reading. Can we approach the rank bound of $N$ readings, and what is the unavoidable excess? Write $\bm(N)$ for the minimum number of readings, all chosen before seeing the data.

For integers $r\ge0$ define
\[
 U(r)=r+\binom r2+\binom r3,\qquad
 V(r)=\binom{r+1}2+\binom{r+2}3.
\]
Let $\rp(N)$ and $\rmn(N)$ be the least nonnegative $r$ with $U(r)\ge N$ and $V(r)\ge N$, respectively.

\begin{thm}\label{t:cubic}
For every $N\ge1$,
\[
           N+\rmn(N)\le\bm(N)\le N+\rp(N),
              \qquad 0\le \rp(N)-\rmn(N)\le2 .
\]
In particular $\bm(N)=N+(6N)^{1/3}+O(1)$. The upper bound is constructive. Neither bound requires an enumeration.
\end{thm}

For ten pairs, Theorem~\ref{t:first} below shows that exactly fourteen readings are needed. For one million pairs the excess lies between 180 and 182. The bounds use two properties of the residual columns. In the lower bound a single coordinate of a residual column determines the corresponding measurement bit by a cubic polynomial. In the construction all square-free monomials of degrees two and three can be assigned distinct outputs. Another $r$ outputs fit in the same residual space.

\paragraph{Model.}
Block $i$ consists of inputs $a_{it}$, $1\le t\le n_i$, with a prescribed nonzero real weight vector $w_i$. Let $W$ denote the matrix of the $N$ forms $u_i=\sum_t w_{it}a_{it}$. A measurement matrix $M$ has $q$ rows and entries zero and one. Exact recovery means that $Ma$ determines $Wa$ for every $a$. More explicitly, whenever $Ma=Ma'$ the equality $Wa=Wa'$ must follow. This is equivalent to either condition below.
\begin{equation}\label{eq:k}
       \ker M\subseteq\ker W\qquad\Longleftrightarrow\qquad W=DM
\end{equation}
for some real matrix $D$. Indeed $Ma\mapsto Wa$ is then well defined and linear on the range and extends linearly. This also covers arbitrary decoding rules. Even deterministic adaptive queries cannot lower the worst-case cost of exact recovery. Take the queries along the branch with every reply zero. Every input in their kernel follows this branch and must have zero output. Thus these fixed queries suffice. All calculations are exact. When the data and weights are rational the same rank conditions work over $\Q$.

\paragraph{Related work.}
After transposition, \eqref{eq:k} is a real matrix factorization with one binary factor, as studied by Slawski, Hein and Lutsik \cite{SHL} and Kueng and Tropp \cite{KT}. In particular, the notion of minimality in \cite[Section 2.3]{KT} asks for inner dimension equal to ordinary rank. For pairs with weights 1 and 2, the rank is $N$ and the least feasible inner dimension is strictly larger for every $N>0$. We estimate the difference. Equivalently, the columns of $W$ must be subset sums of a list of $q$ vectors in $\R^N$, namely the columns of $D$. For the pair problem the target set is exactly $\{e_i,2e_i:1\le i\le N\}$.

In the detecting-matrix problem \cite{Lind} the unknown coordinates themselves are binary. Here the unknowns range over a field. We use the polynomial rank method \cite[Lemma 2.3]{Alon} in a quotient where the linear part disappears. The distinction between the two input models reappears in Appendix~\ref{app}, where dissociated columns provide a necessary condition for a restricted family of tests.

\paragraph{Organization.}
Section~\ref{sec:cubic} proves the two bounds without computation. Section~\ref{sec:capacity} identifies the exact excess with a finite extremal problem and evaluates the first cases. Section~\ref{sec:gen} treats bounded weights and support detection. This last result uses a different construction and is independent of the enumeration. Section~\ref{sec:var} applies it to sign variation. Appendix~\ref{app} uses that application to separate triangular transfer maps.

\section{The cubic excess}\label{sec:cubic}

\subsection{Interpolation in the residual space}
\noindent\textit{Proof of Theorem~\ref{t:cubic}, lower bound.}
In the notation of \eqref{eq:k} we write $M=[X\ Y]$ for the pair problem, with all first coordinates followed by all second coordinates. Reordering the inputs has no effect on the count.
Consider more generally the forms $x_i+\lambda_i y_i$, where $\lambda_i\notin\{0,1,-1\}$. Write $X_i,Y_i$ for the measurement columns of the two inputs and set $Z_i=Y_i-\lambda_i X_i$. For $u_i=x_i+\lambda_i y_i$, the observed vector is $Xu+Zy$. Since $(u,y)$ are free variables, exact recovery is equivalent to linear independence of the $X_i$ modulo $E=\Span\{Z_i\}$. Indeed a nonzero $u$ with $Xu\in E$ can be hidden by choosing $Zy=-Xu$, while independence makes the class of $Xu$ determine $u$. If $r=\dim E$ then $q\ge N+r$.

In each coordinate the possible values of $Z_i$ are $0,1,-\lambda_i,1-\lambda_i$. They are distinct, and the corresponding bit of $X_i$ is $0,0,1,1$. There is an interpolating polynomial of degree at most three with zero constant term. For $\lambda_i=2$ it is
\[
                         f(z)=(2z^3+3z^2-5z)/6.
\]
Take a basis of $E$. Substitution of a linear combination of basis vectors in this polynomial uses coordinatewise multiplication. The linear part vanishes modulo $E$. The remaining products are indexed by multisets of two or three basis elements. They span a space of dimension at most $V(r)$ in the quotient. Independence gives $N\le V(r)$, hence $q\ge N+\rmn(N)$. This dimension estimate allows a different interpolating polynomial for each column.

A consequence for arbitrary nonzero block weights is useful. Suppose $K$ blocks each contain two nonzero weights of different absolute values. In those blocks retain only such a pair and in the remaining blocks retain a single nonzero coordinate. Set all discarded inputs to zero and rescale each output. The same proof gives
\begin{equation}\label{hetero}
                       q\ge N+\rmn(K).
\end{equation}
Indeed, all $N$ principal columns must be independent modulo $E$, and the $K$ paired ones must lie in the polynomial span just described.

\subsection{Pairs, triples and extra evaluations}
\noindent\textit{Proof of Theorem~\ref{t:cubic}, upper bound and gap.}
For $N=1$ the two individual readings suffice. Take $r=\rp(N)\ge2$. We first construct $U(r)$ blocks. Any subfamily then works by setting the other inputs to zero. Begin with every pair and triple $S$ of $[r]=\{1,\ldots,r\}$. The first candidate measurements are indexed by $T\subseteq[r]$ of size at most three. Set $\delta_i(T)=\ind_{\{i\in T\}}$. For each label define columns by
\[
 Z_S=\begin{cases}
 \delta_i-\delta_j & S=\{i,j\},\ i<j,\\
 1-\sum_{i\in S}\delta_i & |S|=3,
 \end{cases}
 \qquad X_S=\ind_{\{Z_S<0\}},\qquad Y_S=Z_S+2X_S .
\]
Every entry of $Z_S$ belongs to $\{-2,-1,0,1\}$, so both measurement columns are binary. All residuals lie in the span of the $r$ functions $h_i=1/3-\delta_i$. A pair gives $h_j-h_i$ and a triple gives $\sum_{i\in S}h_i$.

On these candidate rows one has
\[
 X_{\{i,j\}}=(1-\delta_i)\delta_j\quad(i<j),\qquad
 X_S=\sum_{\{i,j\}\subset S}\delta_i\delta_j-2\prod_{i\in S}\delta_i
       \quad(|S|=3).
\]
For a multilinear polynomial of degree at most three, the coefficient at the monomial indexed by $S$ is recovered by
\[
                 \sum_{T\subseteq S}(-1)^{|S|-|T|}f(T).
\]
Thus if a linear combination of the $X_S$ is affine, the cubic coefficients first force all triple multipliers to vanish. Then the quadratic coefficients force all pair multipliers to vanish. This proves independence modulo the span of the $h_i$ for the pair and triple labels.

\paragraph{Adding $r$ further blocks.}
Treat each row as an evaluation at $h=(h_1,\ldots,h_r)$. Let $\pi$ be the cyclic shift on $[r]$. Add $r$ labels with residuals
\[
           Z_i^*=2h_i+h_{\pi(i)},\qquad X_i^*=\ind_{\{Z_i^*<0\}},
           \qquad Y_i^*=Z_i^*+2X_i^* .
\]
On the first rows $Z_i^*=1-2\delta_i-\delta_{\pi(i)}$ and $X_i^*=\delta_i$. Now append the $r$ rows $h=-e_j$, one per coordinate, evaluating \emph{all} residuals there by their linear formulas in $h$. Each still takes values in $\{-2,-1,0,1\}$. Recompute the binary columns from the residuals by the same sign rule.

Suppose a linear combination of all principal columns equals $\sum c_i h_i$. On the first rows the added columns are affine, so the preceding mixed differences still eliminate the triple and pair multipliers. If the remaining multipliers are $a_i$, then $\sum a_i\delta_i=\sum c_i(1/3-\delta_i)$ on the first rows. In particular $c_i=-a_i$ by subtraction at the empty set and singletons. On the row $h=-e_j$ the left hand side in the original column identity is $a_j+a_{\pi^{-1}(j)}$ and the right hand side is $a_j$. Thus every $a_i$ vanishes. This proves independence modulo the entire span of the $h_i$.

Restrict to the desired $N$ labels. The matrix $[X\ Y]$ has the same rank as $[X\ Z]$, at most $N+r$. Keep a basis of its rows. The omitted readings are linear combinations of those kept. A decoder follows by solving \eqref{eq:k} over $\Q$.

This proves both measurement bounds. Finally $6U(r)=r^3+5r$ and $V(r)=U(r+2)-(2r+3)$. Since $U(r)\le V(r)\le U(r+2)$, the least indices differ by at most two. The inequalities $r^3\le 6U(r)\le(r+1)^3$ for all $r\ge0$ give the claimed asymptotic formula. \hfill\qedsymbol

\begin{ex}[An optimal five-reading scheme]
For three pairs the lower bound is five since $V(1)=2$. In the input order $(x_1,y_1,x_2,y_2,x_3,y_3)$ one may take
\[
 M=\begin{pmatrix}
 0&1&0&1&0&0\\
 1&1&0&0&0&1\\
 0&0&1&1&1&1\\
 0&0&0&1&0&1\\
 0&1&0&0&1&1
 \end{pmatrix},
 \qquad
 D=\begin{pmatrix}
 1&1&0&-1&0\\
 1&0&1&0&-1\\
 -1&0&0&1&1
 \end{pmatrix}.
\]
The three rows of $DM$ are the requested forms. In particular the first output is the sum of readings one and two minus reading four. This version uses the three ordinary pair labels on a three-element set.
\end{ex}

\begin{ex}
At $r=4$ the six pairs and four triples give ten ordinary labels. For these ten we can omit the extra evaluations. The six residual differences span the three-dimensional space of differences of the $h_i$, and a triple adds one dimension. The $h_i$ are independent by evaluation on the empty set and singletons. The 15 candidate rows therefore have rank 14. The accompanying script \texttt{paired\_forms.py} prints a basis. The interpolation argument alone gives a lower bound of 13. Adding the four cyclic labels yields 18 readings for 14 pairs. Both schemes are optimal by Theorem~\ref{t:first}.
\end{ex}

\begin{cor}\label{c:sign}
Suppose each block, after a nonzero rescaling, has entries in $\{0,\pm1,\pm2\}$. Let $K$ count the blocks using both nonzero magnitudes. The minimum $q$ satisfies
\[
                    N+\rmn(K)\le q\le N+\rp(K)+1 .
\]
For nonnegative weights the extra one can be omitted.
\end{cor}
\begin{proof}
Apply \eqref{hetero}. For the upper bound handle the absolute weights. In each mixed block group equal weights by giving all their inputs the same measurement column. Each other block needs only one reading. Zero weights use zero columns. Now complement every column attached to a negative weight and include one extra reading of the sum of those inputs. Subtract this last reading from each of the modified readings. The result is the original scheme applied to sign-adjusted inputs.
\end{proof}

\begin{rem}
Coefficient arithmetic matters. For a common irrational $\lambda$, exact recovery of $x_i+\lambda y_i$ requires $2N$ readings. The kernel of a binary measurement matrix has a rational basis, while no nonzero rational vector lies in the kernel of these targets. This illustrates the role of the integer hypothesis below.
\end{rem}

\section{An exact capacity problem}\label{sec:capacity}

The cubic estimates leave an integer gap. We give an exact formulation that uses only the excess dimension. It yields the first fourteen minima, and also a reduction for heterogeneous blocks.

Put $\mathcal A=\{-2,-1,0,1\}$. For any finite matrix $Z$ over this alphabet let $X(Z)$ be the entrywise indicator of negativity. Write
\[
  \gamma(Z)=\rank[Z\ \ X(Z)]-\rank Z,\qquad
  C(r)=\max\{\gamma(Z):\rank Z\le r,\ Z\text{ over }\mathcal A\}.
\]
Ranks are over $\Q$, equivalently over $\R$. We allow empty matrices. Repeated or zero rows can be dropped, and the same holds for columns. A matrix of rank $s$ then has at most $4^s-1$ rows and at most $4^s-1$ columns, by restriction to basis columns and basis rows. The maximum is therefore finite and attained.

\begin{prop}\label{p:capacity}
For all $N,r\ge0$, with $\bm(0)=0$,
\[
                     \bm(N)\le N+r\quad\Longleftrightarrow\quad N\le C(r).
\]
In particular $U(r)\le C(r)\le V(r)$.
\end{prop}
\begin{proof}
A scheme with $q\le N+r$ has residual matrix $Z=Y-2X$ of rank at most $q-N\le r$, with $X=X(Z)$ and $\gamma(Z)=N$. Conversely, if $\gamma(Z)\ge N$, select $N$ columns of $X(Z)$ independent modulo the column space of $Z$. Keep the corresponding columns of $Z$. Independence persists when the residual space shrinks. Set $Y=Z+2X$ on these columns. The two measurement matrices $X,Y$ are binary and their concatenation has rank at most $N+r$. A basis of its rows suffices. Apply the upper and lower bounds in the proof of Theorem~\ref{t:cubic} to obtain the bounds.
\end{proof}

\begin{cor}\label{c:mix}
Suppose each of the $N$ nonzero weight vectors can be rescaled to weights in $\{0,1,2\}$, and $K$ blocks use both positive magnitudes. The minimum number of readings is exactly
\[
                            N-K+\bm(K).
\]
For signed weights in $\{0,\pm1,\pm2\}$ the complementing trick of Corollary~\ref{c:sign} gives the upper bound $N-K+\bm(K)+1$.
\end{cor}
\begin{proof}
Grouping equal weights gives the upper bound. For the reverse inequality restrict each mixed block to one pair and each remaining block to a single nonzero coordinate. Rescale the singleton outputs. The $N$ principal columns must be independent modulo the space spanned by the $K$ residuals. Write $s$ for its dimension. The mixed blocks already imply $K\le C(s)$, hence $\bm(K)\le K+s$. Since $q\ge N+s$, the formula follows.
\end{proof}

\subsection{Exact minima through fourteen pairs}

\begin{thm}[Computer-assisted]\label{t:first}
One has $C(1)=1$, $C(2)=3$ and $C(3)=7$. Consequently
\[
 \bm(N)=N+
 \begin{cases}
 1 & N=1,\\
 2 & 2\le N\le3,\\
 3 & 4\le N\le7,\\
 4 & 8\le N\le14 .
 \end{cases}
\]
\end{thm}
\begin{proof}
Only the upper bounds for the capacities require enumeration. We describe the finite reductions and give two implementations. In dimension $r$ write $b=U(r)$ and $m=r+b+1$. Suppose a matrix of rank exactly $r$ violates the proposed bound. Its augmented rank is at least $r+b+1=m$. Repeated or zero rows in $Z$ give repeated or zero rows in the augmented matrix, so after removing them at least $m$ rows remain. Pick an $r$-by-$r$ minor $B$ of largest absolute determinant. In the corresponding basis of columns, the rows are distinct members of
$\Omega=\mathcal A^r\setminus\{0\}$. Each column is a linear form $x\mapsto xw$ on those rows. On the pivot rows $Bw=y\in\mathcal A^r$. By Cramer's rule every coordinate of $w$ has absolute value at most one, since a numerator is another minor or zero. The common denominator divides $|\det B|$.

Let $\Delta_r$ be the maximum absolute determinant for $r$-by-$r$ matrices over $\mathcal A$. Each entry can be moved to one of the endpoints $-2,1$ without decreasing the absolute determinant, by separate affinity. Evaluating the $2^{r^2}$ endpoint matrices gives $\Delta_1=2$, $\Delta_2=6$, $\Delta_3=27$. It suffices to enumerate
\[
 w=c/d,\qquad 1\le d\le\Delta_r,\quad c\in\Z^r,\quad
 0<\|c\|_\infty\le d,\qquad \gcd(c_1,\ldots,c_r,d)=1 .
\]
For each $w$ record the sets
\[
  G_w=\{x\in\Omega:xw\in\mathcal A\},\qquad
  H_w=\{x\in G_w:xw<0\}.
\]
Discard $G_w$ of size below $m$. Starting with $\Omega$, for each distinct remaining $G_w$ adjoin all intersections $R\cap G_w$ with sets already present, retaining sets of size at least $m$ and keeping the old sets as well.

\paragraph{Why intersections suffice.}
Intersect the domains of the actual nonzero columns of the putative counterexample. Every partial intersection contains the original rows. Thus no pruning by the size threshold can have removed this intersection. The resulting set $R$ contains every original row, hence has size at least $m$ and spans $\Q^r$. On $R$ form the $r$ coordinate columns and adjoin the indicators of $R\cap H_w$ for all $w$ with $R\subseteq G_w$. The rank is at least that of the initial augmented matrix, since restricting back to its rows and retaining its sign columns recovers the original coordinate and sign data. Thus an augmented rank of at least $m$ must occur. This argument permits adding extra rows and extra columns at the same time.

\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$r$ & $\Delta_r$ & $m$ & Domains & Intersections & Ranks computed & Rank $\ge m$\\\midrule
1 & 2 & 3 & 1 & 1 & 0 & 0\\
2 & 6 & 6 & 17 & 44 & 29 & 0\\
3 & 27 & 11 & 664 & 88\,026 & 79\,539 & 0\\
\bottomrule\end{tabular}
\end{center}

The script \texttt{small\_rank.py} uses integer elimination after discarding sets of deficient coordinate rank and those with at most $b$ distinct nonzero sign columns. The latter cannot add more than $b$ dimensions. Columns with equal $G_w$ may have different signs, so the script keeps every distinct $H_w$ for each such domain. Its integer elimination scales a column by a nonzero pivot, subtracts a multiple of the pivot column, and divides out the common factor. Each operation preserves rank over $\Q$. The table gives its counts. No counterexample occurs. Starting with $C(0)=0$, the checks cover smaller ranks by induction. The lower bounds are supplied by the explicit construction. Since $U(4)=14$, Proposition~\ref{p:capacity} gives the last interval of minima without determining $C(4)$.
\end{proof}

\paragraph{A second enumeration with unrestricted pivots.}
There is a check that avoids both the largest-minor choice and the coefficient bound. In the coordinates supplied by any $r$ independent columns, choose \emph{any} $r$ independent rows $B$. Each nonzero column is specified by its values $y\in\Omega$ there, hence has coefficient vector $B^{-1}y$. We allow all such vectors, even when a coordinate has modulus greater than one. For each one compute $G_w$ and $H_w$ on all of $\Omega$.

The program \texttt{capacity\_crosscheck.py} enumerates invertible row sets, keeping one representative under coordinate permutations. This suffices because the order of the chosen basis columns is immaterial, and the order of the pivot rows merely permutes the entries of $y$. For each representative it closes $\Omega$ under intersection with the domains just computed, by a breadth-first search, discarding sets of size below $m$. Every retained set contains the pivot rows. The full list of sign columns on such a set $R$ is independent of which pivot basis produced it. Indeed, any nonzero form taking values in $\mathcal A$ on $R$ takes a nonzero vector of values in $\mathcal A^r$ on any such basis. The program therefore checks the rank once per distinct $R$, but continues the search separately for each basis. An initial family with fewer than $m-r$ eligible forms, or a row set with fewer than $m-r$ distinct nonzero sign columns, cannot reach rank $m$.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$r$ & Invertible row sets & Representatives & Distinct row sets visited & Rank $\ge m$\\\midrule
1 & 3 & 3 & 0 & 0\\
2 & 95 & 50 & 76 & 0\\
3 & $34\,679$ & $5\,940$ & $441\,688$ & 0\\\bottomrule
\end{tabular}
\end{center}

This second test uses elimination modulo the prime $P=2^{31}-1$. It is exact for the decision in question. In the matrix consisting of $r$ coordinate columns and the sign columns, at most $r$ columns have entries of modulus greater than one. By Hadamard's inequality every $m$-rowed square minor has absolute value at most $2^r m^{m/2}<P$ for the three values of $m$ used here. Thus rank at least $m$ over $\Q$ would give rank at least $m$ modulo $P$. The unrestricted search confirms the first computation. The different counts reflect different families of domains. Both tests rely on the same reduction to sign columns on intersections.

\section{Arbitrary bounded integer weights}\label{sec:gen}

Fix $H\ge1$. From now on assume $w_{it}\in\Z$ and $|w_{it}|\le H$, allowing different lengths and weights in every block. Fix $h\ge2$ with $2^{h-1}\ge H$. For every integer $|v|\le H$ choose a Boolean function $f_v$ on $h$ bits such that
\begin{equation}\label{eq:bool}
               \sum_{\xi\in\{0,1\}^h}(-1)^{h-|\xi|} f_v(\xi)=v.
\end{equation}
Here $|\xi|$ is the number of ones. Select $|v|$ vertices having the desired sign and take their indicator, using the zero function for $v=0$. The left side is the coefficient of the full monomial in the multilinear expansion.

\begin{prop}\label{p:det}
If $\binom rh\ge N$, exact recovery is possible with
\[
                        N+\sum_{j=0}^{h-1}\binom rj
\]
binary readings. Taking the smallest such $r$ gives $N+O_H(N^{1-1/h})$ for $h$ chosen minimally subject to the stated restrictions.
\end{prop}
\begin{proof}
Assign a different $h$-subset $S_i$ of $[r]$ to each block. Use one row for every subset of size less than $h$ and one for every assigned $S_i$. In row $T$, column $(i,t)$, evaluate $f_{w_{it}}$ on the membership bits of $T$ at the positions of $S_i$ in increasing order. The mixed difference over the subsets of $S_i$ gives $w_{it}$ by \eqref{eq:bool}. For any other label a missing position causes cancellation. Thus the same difference on the readings returns $u_i$.
\end{proof}

\subsection{Detection with a support constraint}

For $1\le s\le N$ let $q_s(W)$ be the minimum cost of a binary matrix satisfying
\begin{equation}\label{eq:detection}
             Ma=0\quad\Longrightarrow\quad
             Wa=0\quad\text{or}\quad |\supp(Wa)|>s .
\end{equation}
The support counts nonzero \emph{outputs}. This requirement separates zero output from a nonzero output on at most $s$ blocks. Indeed if $Ma=Ma'$ and $Wa'=0$, then $a-a'$ belongs to the kernel and $W(a-a')=Wa$. The converse follows by taking $a'=0$. Two such nonzero outputs need not be distinguished. Indeed their difference can occupy $2s$ blocks. At $s=N$ this is exact recovery. Restricting the input to any $s$ blocks gives $q_s(W)\ge s$ by rank. For the pairs in Theorem~\ref{t:cubic} the same restriction gives $q_s(W)\ge\bm(s)\ge s+\rmn(s)$.

\begin{thm}\label{t:support}
For fixed $H$, uniformly over all block lengths, all the indicated integer weights and every $1\le s\le N$,
\[
                     s\le q_s(W)\le s+O_H\big(N/\ln(2N)\big).
\]
In particular $q_s(W)/s\to1$ whenever $s\ln N/N\to\infty$.
\end{thm}

The independence of every small set of columns has been studied for random sign matrices by Ferber, Sah, Sawhney and Zhu \cite{FSSZ}. Here we require product columns to implement the weights by mixed differences. The error is additive. For small $s$ the theorem makes no claim of relative optimality. For $s=N$ the deterministic result in Proposition~\ref{p:det} has the smaller error. The point here is to keep arbitrary bounded integer weights while distinguishing all supports up to a prescribed size. We first prove a subspace estimate with explicit dependence on the relative codimension.

\begin{lem}\label{l:sub}
Let $y_1,\ldots,y_l$ be independent uniform binary vectors of length $Q$ viewed over any prime field $\F_p$. There are $c_l,C_l>0$, independent of the prime, such that for every $0<\beta\le1$ and every subspace $V$ of codimension at least $\beta Q^l$,
\[
          \Pr(y_1\otimes\cdots\otimes y_l\in V)\le C_l e^{-c_l\beta Q}.
\]
\end{lem}
\begin{proof}
For $l=1$ expose the free coordinates in a system of linear equations for $V$. Each pivot bit has probability at most $1/2$ of taking the required value. For the induction, regard forms in $V^\perp$ as $Q$ slices on the last $l-1$ factors. Let $D_i$ be the space of $i$th slices of those forms whose earlier slices vanish. The kernel of the slice map at step $i$ is exactly the space of forms with the first $i$ slices zero. Summing successive dimension drops gives $\sum_i\dim D_i=\operatorname{codim}V$. At least $\beta Q/2$ of the spaces have dimension at least $\beta Q^{l-1}/2$, since each dimension is at most $Q^{l-1}$.

Among these spaces the expected fraction for which the remaining tensor belongs to $D_i^\perp$ is at most $C_{l-1} e^{-c_{l-1}\beta Q/2}$. By Markov's inequality, the probability of losing more than half is at most twice this quantity. Otherwise at least $\beta Q/4$ indices remain. At each choose a form whose $i$th slice evaluates nontrivially. With the last factors fixed, these equations on the first vector have different leading positions. The conditional probability is at most $2^{-\beta Q/4}$. Adding the two errors proves the assertion. This use of a fraction of the slices keeps the estimate effective even when $\beta$ tends to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:support}]
Choose binary vectors $x_{ij}$ of lengths $Q_j$ for $1\le i\le N$, $1\le j\le h$. Adjoin a coordinate at zero with value zero to each. For $0\le k_j\le Q_j$ take a row with entries
\[
             f_{w_{it}}\big(x_{i1}(k_1),\ldots,x_{ih}(k_h)\big)
                   \quad\text{in column }(i,t).
\]
Take mixed differences between positive indices and the zero indices. If one selected bit is zero, the terms cancel in pairs. Otherwise \eqref{eq:bool} applies. Thus $Ma=0$ implies $Xu=0$, where $u=Wa$ and the $i$th column of $X$ is $x_{i1}\otimes\cdots\otimes x_{ih}$. It suffices to make every set of at most $s$ columns of $X$ independent over $\R$, at total cost $\prod_j(Q_j+1)$.

\paragraph{Parameters.}
It suffices to treat large $N$ since grouping equal weights costs at most $2HN$ readings. Write $l=h-1$ and let $K$ be a large fixed constant depending only on $h$, specified below. Set
\[
 L=\ln N,\quad Q=\lfloor L/(4l)\rfloor,\quad M_0=Q^l,\quad
 \alpha=s/N+K/L,\quad J=\lceil\alpha N/M_0\rceil .
\]
Use length $Q$ for the first $l$ factors and length $J$ for the last. For large $N$ we have $K/L\le\alpha\le2$. Thus
\[
 (Q+1)^l(J+1)\le(1+1/Q)^l(\alpha N+2M_0)=s+O_h(N/L).
\]
By Bertrand's postulate choose a prime between $N^{1/10}$ and $2N^{1/10}$, using the integer part of $N^{1/10}$ as the lower endpoint. Work over $\F_p$ for this prime $p$.

\paragraph{The first factors.}
Assign cyclically all $T=(2^Q-1)^l\le N^{1/4}$ products of $l$ nonzero binary vectors. Call each such product a type. Its Cartesian support determines the supports of its individual factors. For every subspace of codimension at least $\beta M_0$, the fraction of columns whose type is in the subspace is bounded by
\begin{equation}\label{eq:freq}
   C_l e^{-c_l\beta Q}(1-2^{-Q})^{-l}+T/N
       \le C e^{-c\beta Q}+T/N .
\end{equation}
This holds simultaneously by Lemma~\ref{l:sub} and the cyclic assignment. Choose the last factors by independent fair bits.

\paragraph{Relations of small support.}
For a fixed nonzero coefficient vector of support size $t$, the sum of its columns vanishes with probability at most $2^{-J}$. Indeed each slice of the last factor has at least one active bit multiplying a nonzero type, and the slices are independent. Put $\tau=M_0^{-4}$. The probability of any relation with $1\le t<N\tau$ is at most
\[
 \exp\{N[H_e(\tau)+\tau\ln(p-1)]-J\ln2\}=o(1),
\]
where $H_e$ is binary entropy in natural logarithms. We used the binomial tail bound obtained by expanding $(\tau+1-\tau)^N$. The positive part of the exponent is $O_h(NL/M_0^4)$, whereas $J\ge KN/(M_0L)$ and $L^2/M_0^3\to0$ since $l\ge1$. This bound is uniform and also covers the entire range of supports if $s<N\tau$.

\paragraph{How many independent types remain?}
Fix a coefficient vector with $N\tau\le t\le s$ active indices. Call a type frequent if it occurs at least $N\tau/(2T)$ times among the active indices. The other types cover at most $N\tau/2$ active indices. Thus the frequent types cover at least $t/2$. Write $d$ for the dimension of the span of these frequent types. We claim
\begin{equation}\label{eq:gap}
                         dJ\ge t+KN/(4L).
\end{equation}
If $t<\alpha N/4$, apply \eqref{eq:freq} with $\beta=1/2$. Its right side is below $\tau/2$ for large $N$, so $d\ge M_0/2$. Hence $dJ-t\ge\alpha N/4$.

If $t\ge\alpha N/4$, take $D>\max(2,16C)$ and $\beta=\ln(D/\alpha)/(cQ)$. Uniformly for $K/L\le\alpha\le2$ this lies in $(0,1)$ for large $N$ and the bound in \eqref{eq:freq} is below $\alpha/8$. Thus $d\ge(1-\beta)M_0$. There is a constant $C'_h$ independent of $K$ such that $\alpha\beta\le C'_h/L$, since $\sup_{0<x\le2}x\ln(D/x)<\infty$. We obtain $dJ-t\ge(K-C'_h)N/L$. Taking $K>\max(2C'_h,40)$ proves \eqref{eq:gap} in both cases.

\paragraph{Vanishing on the remaining supports.}
Choose a basis of $d$ frequent types. Conditional on the bits of all other types in one slice, vanishing prescribes at most one value for the weighted sum within each basis type. These sums are independent. A sum of $u$ fair bits with nonzero coefficients modulo $p$ takes any specified value with probability at most $1/p+|\cos(\pi/p)|^u$. Indeed each nontrivial character contributes a product of $u$ factors of modulus at most $|\cos(\pi/p)|$ in Fourier inversion. Here $u\ge N/(2M_0^4T)$, so $u/p^2\ge N^{1/2}$ for sufficiently large $N$. The error is at most $\exp(-c_0\sqrt N)$ for an absolute $c_0>0$.

As $dJ=O_h(N)$, the probability for a fixed coefficient vector is at most $(1+o(1))p^{-dJ}$ uniformly. Summing over supports and over at most $p^t$ coefficient vectors on each support gives by \eqref{eq:gap}
\[
              (1+o(1))2^Np^{-KN/(4L)}=o(1),
\]
since $\ln p\ge L/10$ and $K>40$. With positive probability no such relation exists. For this choice, every nonempty set of at most $s$ columns has a nonzero minor modulo $p$. As $X$ has integer entries, each of these minors remains nonzero over $\R$. No reduction of the input vector or its weights modulo $p$ is needed. The rank lower bound follows by restriction to $s$ blocks.
\end{proof}

\subsection*{What the two constructions measure}
Consider one pair with coefficients 1 and 2. In \eqref{eq:bool} with $h=2$ we may take $f_1(x,y)=xy$ and $f_2(x,y)=\ind_{\{x=y\}}$. The second mixed difference is
\[
           f_2(x,y)-f_2(x,0)-f_2(0,y)+f_2(0,0)=2xy .
\]
Thus the same four evaluations can implement both weights at once, by using different Boolean functions at different input coordinates. One mixed difference now measures a linear combination of the \emph{outputs}, with coefficients determined by the tensor columns. Theorem~\ref{t:support} arranges these combinations to exclude small supports.

If the task is exact recovery of all pairs, Proposition~\ref{p:det} with $h=2$ has excess of order $\sqrt N$ in its stated count. Theorem~\ref{t:cubic} exploits the special pair of magnitudes to bring this to order $N^{1/3}$. For $0<s<N$ the construction in Theorem~\ref{t:support} gives a uniform additive error. Its optimal order remains undetermined.

\section{Sign variation with binary readings}\label{sec:var}
Fix $0<\theta<1$. For a real sequence $a$ let $\var(a)$ count changes of sign after removal of all zero entries. Let $d_\theta(m)$ be the minimum number of binary rows of length $m$ whose common kernel contains no nonzero vector with $\var(a)<\theta m$. For unrestricted real rows the minimum is $\lceil\theta m\rceil$. Use the first $\lceil\theta m\rceil$ polynomial moments and the sign argument below. For context on the classical relation between sign variation and total positivity see \cite{Karp}. The restriction to binary rows is the issue here.

\begin{thm}\label{t:var}
For every fixed $0<\theta<1$,
\[
 \theta\le\liminf_m d_\theta(m)/m\le\limsup_m d_\theta(m)/m
                                      \le\theta(1-\ln\theta).
\]
\end{thm}
\begin{proof}
Restriction to $\lceil\theta m\rceil$ coordinates gives the lower bound. Choose $\theta<\theta'<1$ and fix an integer $L\ge2$. Split the sequence into $N=\lfloor m/L\rfloor$ consecutive blocks of length $L$ and measure the remaining entries individually. For $0\le j<L$ apply Theorem~\ref{t:support} with $s=\lfloor\rho_jN\rfloor$ to the weights and densities
\[
     w_t^{(j)}=\binom tj\quad(0\le t<L),\qquad
     \rho_0=1,\quad \rho_j=\min(1,\theta'L/j)\quad (j>0).
\]
The weights are bounded as $m$ varies with $L$ fixed, and each support bound is at least one for sufficiently large $m$. Since $L$ is fixed, the sum of the $L$ error terms is $O_L(N/\ln(2N))=o(m)$.

If a nonzero sequence is missed, there is a least $j$ for which some block has nonzero $j$th moment, because the binomial matrix is triangular with unit diagonal. Then $\rho_j<1$ and more than $\rho_j N$ blocks have this property. Each such block has at least $j$ sign changes. Otherwise place a root between successive nonzero entries of opposite signs, one per change. The resulting polynomial, up to an overall sign, has positive scalar product with the block and degree below $j$. This contradicts the vanishing lower moments since the binomial polynomials span that space. Summing the changes internal to these blocks gives more than $\theta'LN$ changes, exceeding $\theta m$ for large $m$.

Divide the cost by $m$ and take $m\to\infty$ at fixed $L$, then $L\to\infty$. The upper bound is
\[
          \lim_{L\to\infty}\frac1L\sum_{j=0}^{L-1}\rho_j
           =\int_0^1\min(1,\theta'/x)\,dx=\theta'(1-\ln\theta').
\]
Let $\theta'$ decrease to $\theta$.
\end{proof}

\paragraph{Open problems.}
Does $C(r)=U(r)$ hold for $r\ge4$? This would replace both bounds of Theorem~\ref{t:cubic} by the formula $\bm(N)=N+\rp(N)$. The cases $r\le3$ leave this open. Even the leading order of the excess for the pairs $x_i+3y_i$ is not determined by the arguments here. Another question is whether the support-constrained theorem admits an explicit deterministic construction with the same error term when $s=\lfloor\rho N\rfloor$ for fixed $0<\rho<1$. In the sign-variation problem it remains to close the gap between the rank lower bound and the integral upper bound.

\appendix
\section{Application to triangular transfer maps}\label{app}

A triangular array of bits $e_{t,i}$, $1\le i\le t\le m$, defines
\[
 B_{t,i}=B_{t-1,i}+e_{t,i}B_{t,i-1},\qquad
 B_{i-1,i}=x_i,\qquad B_{t,0}=b_t .
\]
Observe the diagonal $B_{i,i}$ and the final values $B_{m,i}$. The formal map is the linear map from $(x,b)$ to these observations. A test fixes a binary vector $b$ and reads the entire affine dependence on the free variables $x$. The constants can be isolated by setting $x=0$. Let $q_{\rm bin}(m)$ be the minimum number of fixed tests separating all distinct formal maps. Different bit arrays may define the same map.

\begin{thm}\label{t:array}
In this model,
\[
                 \limsup_{m\to\infty}q_{\rm bin}(m)/m
                        \le (1+\ln 2)/2 .
\]
\end{thm}

\subsection{The first differing row}
Use coordinate vectors $\epsilon_i$ and matrix units $E_{ij}$. Set
\[
 A_t=\sum_{i=2}^{t}e_{t,i} E_{i,i-1},\quad
 P_0=I,\quad P_t=(I-A_t)^{-1}P_{t-1},\quad
 K_{\cdot,t}=e_{t,1}P_{t-1}^{-1}\epsilon_1 .
\]
Set $v_0=x$, with coordinates not yet reached by the array left at their initial values. At step $u$ the recurrence is $(I-A_u)v_u=v_{u-1}+e_{u,1}\epsilon_1 b_u$. Induction yields
\[
 v_u=P_u\left(x+\sum_{t\le u} K_{\cdot,t} b_t\right).
\]
The observed linear part consists of $P_m$ and $d_i=\epsilon_i^{\mathsf T}P_i$. Together with $K$ these determine the formal map. Conversely the final response to the base is $P_m K$ and $P_m$ is invertible. Thus a collision of distinct maps requires equal observed linear parts and a nonzero $K-K'$ annihilating all test profiles.

Let $a$ be $(-1)^r$ times the first nonzero row of $K-K'$, with row index $r+1$. For $r=0$ it is ternary. For $r\ge1$ the first-level bits agree and equal one at every time $t$ with $a_t\ne0$. At these times
\begin{equation}\label{eq:box}
 t\ge 2r+2,\qquad
 |a_t|\le\min\left\{\binom{t-r-2}r,\binom{m-t+r}r\right\}.
\end{equation}
Indeed, in $P_{t-1}^{-1}=(I-A_1)\cdots(I-A_{t-1})$ a contribution requires $r$ strictly decreasing jump times, the last at least $r+1$. This excludes $t\le r+1$. For $t\ge r+2$, multiplying the difference by the common $d_{r+1}$ extracts the same row since the lower-index rows agree. The identity
\[
 d_{r+1}P_{t-1}^{-1}=\epsilon_{r+1}^{\mathsf T}
                    (I-A_{r+2})\cdots(I-A_{t-1})
\]
leaves $r$ jumps among $t-r-2$ times. All terms have the same sign in each array. This proves the support and first bound. Multiplication by the common $P_m$ likewise preserves the first differing row. In $P_mP_{t-1}^{-1}$ the $r$ jumps have weakly increasing times from $t$ through $m$ because each inverse factor permits multiple successive jumps. Counting multisets proves the other bound. For $r=1$, the original inverse formula also gives
\begin{equation}\label{eq:lips}
        |a_t-a_u|\le |t-u|\qquad(a_ta_u\ne0),
\end{equation}
since at those times the values are differences of two cumulative sums of bits.

\subsection{Bounding the number of sign changes}
\begin{lem}\label{l:alt}
Let $d=\var(a)$. If $1\le r\le d$, then
\[
                       [2(d+1-r)]^r\le 2(m-3r-1)^r .
\]
\end{lem}
\begin{proof}
Choose times $T_0<\cdots<T_d$ with alternating nonzero values. For the first array define $H_k(t)$ to count chains $u_{k+1}<\cdots<u_2<t$ with $u_i\ge i$ and $e_{u_i,i}=1$, setting $H_0=1$. At the selected times the two arrays have equal counts in orders $k<r$ and difference $a_t$ at order $r$, by the original inverse product. Write $\Delta f(t)=f(t+1)-f(t)$. Then
\[
              \Delta H_k(t)=w(t)\widetilde H_{k-1}(t),\qquad
               w(t)=e_{t,2},
\]
where the tilde shifts the initial level up by one. Use zero for undefined bits. Each subsequent step uses the analogous identity at the next level.

We record how differences act on averages. Selecting $T_0,\ldots,T_d$ from the time list is a product of deletions, with the identity allowed for an unchanged list. Each deletion is a row-stochastic matrix with one more column than rows and row $i$ supported in $\{i,i+1\}$. We will also use factors of this shape allowing both entries to be positive. For such products $P$ define $C(P)_{ij}=\sum_{k\le j}(P_{ik}-P_{i+1,k})$, dropping the last input column and output row. Summation by parts gives $\Delta P=C(P)\Delta$. Surjectivity of the forward difference implies $C(PQ)=C(P)C(Q)$. For a single bidiagonal factor $A$ the two possible entries in row $i$ of $C(A)$ are $A_{ii},A_{i+1,i+2}$. In particular $C(P)$ is nonnegative.

When $C(P)w$ is positive, normalizing the rows of $C(P)\operatorname{diag}(w)$ keeps this product structure with stochastic factors. Indeed write $C(P)=D_1\cdots D_l$, put $v_{l+1}=w$ and $v_j=D_jv_{j+1}$. Replace $D_j(a,b)$ by $D_j(a,b)v_{j+1}(b)/v_j(a)$. At a zero denominator put unit mass at $a$ instead. Such rows cannot be reached from positive initial masses. The other factors telescope to the desired averages.

At depth $s$ there are $d+1-s$ output positions, indexed from zero. Let $\ell=r-s$ and let $P,P'$ be the two current averaging matrices on the shifted chain counts. The averaged counts agree for $k<\ell$. Let $z$ denote their difference at order $\ell$. Initially $z$ is alternating. When $\ell\ge2$, equality at order one gives the common masses
$\mu=C(P)w=C(P')w'$. A zero mass would make each summand in both weighted averages vanish. The recurrence for $\Delta H_\ell$ would then make the corresponding consecutive values of $z$ agree, contradicting alternation. Normalize as above. The new list $z^{\rm new}_i=(z_{i+1}-z_i)/\mu_i$ still alternates, and taking differences and dividing by the common masses preserves all required lower-order equalities. At $\ell=1$ use $\mu_i=|z_{i+1}-z_i|$ to finish with unit moduli.

Set $q=d+1-r$ and $D=T_d-T_0-r+1\le m-3r-1$ by \eqref{eq:box}. At depth $s$, row $i$ is supported between $T_i$ and $T_{i+s}-s$. This is true at depth zero. For the next step the cumulative difference is zero before the first possible entry of row $i$ and from the last possible entry of row $i+1$ onwards. Normalization cannot enlarge this support, proving the induction. Its corresponding row sum in $C(P)$ is the difference of the means of rows $i+1$ and $i$ of $P$. The masses of $q$ successive rows starting at $j$ therefore sum to at most
\[
                 T_{j+q+s}-s-T_j\le D.
\]
Indeed $T_j\ge T_0+j$ and $T_{j+q+s}\le T_d-(d-j-q-s)$, where $d=q+r-1$. At the last step the absolute difference is bounded by the sum of the two arrays' masses, giving $2D$ instead.

Let $L_s$ be the minimum average of $\ln|z_i|$ over $q$ consecutive indices. Alternation gives $|z_{i+1}-z_i|\ge2\sqrt{|z_{i+1}z_i|}$. Applying concavity of the logarithm to the masses gives
\[
              L_{s+1}\ge L_s+\ln(2q/D)-\ind_{\{s=r-1\}}\ln 2 .
\]
Here the two shifted length-$q$ windows of $\ln|z|$ each have average at least $L_s$. The mean of $\ln\mu_i$ is at most the logarithm of the mean mass. Also $D\ge q>0$ since the selected times are strictly increasing. Initially $L_0\ge0$ by integrality, and $L_r=0$. Summation proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:array}]
Fix $1/2<\theta<1$. If $d\ge r\ge R\ge1$, Lemma~\ref{l:alt} implies $2d\le 2^{1/R}m-r-3$. If $d<r$, then $d\le\min(r-1,m-2r-2)<m/3$ by \eqref{eq:box}. Choose $R$ large enough that $r\ge R$ implies $d<\theta m$. Theorem~\ref{t:var} treats all these differences.

There are at most $R2^{2Rm}$ possible differences with $r<R$, since the relevant rows depend only on the first $R$ levels. Their entries have absolute value at most $m^R$. A uniform binary profile annihilates a fixed nonzero vector with $s$ nonzero entries with probability at most
\[
                  2^{-s}\binom{s}{\lfloor s/2\rfloor}
                          \le\min(1/2,C/\sqrt s).
\]
This is the antichain argument of Erd\H{o}s \cite{Erdos}. Complementing bits at negative coefficients reduces the event to a prescribed sum of positive weights. Its subsets form an antichain. A uniform maximal chain hits at most one member and visits each set of size $j$ with probability $1/\binom sj$.

For $s\le\sqrt m$ the integer bound gives at most $\exp(O_R(\sqrt m\ln m))$ possible vectors by choosing their positions and values. With $\lceil C_Rm/\ln m\rceil$ independent binary tests their total failure probability tends to zero using the bound $1/2$. For the others use $Cm^{-1/4}$ and the bound $R2^{2Rm}$, choosing $C_R>8R\ln2$. These extra tests cost $o(m)$. Let $\theta$ decrease to $1/2$ in Theorem~\ref{t:var}.
\end{proof}

\clearpage
\subsection{Finite certificates}
Put a one at time 1 in the first test. The observation $B_{1,1}=x_1+e_{1,1}b_1$ then determines $e_{1,1}$. To rule out $r=0$, require all subset sums of the columns at times $2,\ldots,m$ to be distinct over the integers. This property, called dissociation, is also necessary. Close every level above the first and set $e_{1,1}=0$. Only the final sum of the selected base inputs then varies.

For $r\ge1$ enumerate the integer vectors supported and bounded as in \eqref{eq:box} in the kernel of the test matrix, discarding those violating \eqref{eq:lips} for $r=1$. A certificate passes if none remains except zero. This condition is sufficient. The enumeration need not decide whether a surviving vector is realizable by an array.

\begin{center}\small
\begin{tabular}{@{}rcl@{}}\toprule
Tests & Sides & Columns starting at time 2, for the largest side\\ \midrule
1 & 2 & 1\\
2 & 3 & 1, 2\\
3 & 4--5 & 5, 6, 1, 3\\
4 & 6 & 9, 12, 1, 2, 5\\
5 & 7--8 & 14, 28, 1, 2, 5, 9, 18\\
6 & 9--10 & 21, 45, 23, 30, 59, 32, 48, 58, 38\\
7 & 11--13 & 8, 85, 30, 40, 10, 102, 6, 45, 75, 51, 120, 34\\
8 & 14 & 8, 85, 30, 40, 10, 102, 6, 45, 75, 51, 120, 34, 128\\
\bottomrule\end{tabular}
\end{center}

Read each column from its least significant bit, padding with zeros to the number of tests. Use the prefix of length $m-1$ for each smaller side and the code 1 at time 1. The script \texttt{boundary.py} checks every listed side. It performs exact elimination from the right, enumerates free variables over their integer ranges and verifies the solved coordinates. This proves the upper bounds independently of any catalogue.

For a certificate with $q$ tests the dissociation condition requires a family of $m-1$ vectors in dimension $q$. The largest dissociated binary families in dimensions one through seven have sizes $1,2,4,5,7,9,12$, using the elementary one-dimensional case and McKay's catalogue \cite{McK} for the others. Each line of the table starts at the first side for which $q-1$ tests cannot satisfy this condition, taking the maximum size in dimension zero to be zero. Thus, conditional on the cited catalogue, the displayed test counts are minimal. No asymptotic result above relies on the catalogue.

\clearpage
\section{Finite bounds and reproducibility}\label{sec:check}
The source archive includes four self-contained programs in \texttt{anc/}. Use Python 3.10 or later with the standard library, with assertions enabled. Run each file directly. No data downloads or random seeds are needed. The rank test in \texttt{small\_rank.py} suffices for the finite computation in Theorem~\ref{t:first}. The alternative \texttt{capacity\_crosscheck.py} tests unrestricted pivots. Both print their enumeration counts and check them against the tables in Section~\ref{sec:capacity}.

The next table combines the bounds from Theorem~\ref{t:cubic} with the computer-assisted lower bounds from Theorem~\ref{t:first}. Equal entries in the first five columns are exact minima.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
Number of pairs $N$ & 1 & 3 & 7 & 10 & 14 & 25 & 120 & 1000 \\ \midrule
Lower bound for $\bm(N)$ & 2 & 5 & 10 & 14 & 18 & 29 & 128 & 1017 \\
Upper bound for $\bm(N)$ & 2 & 5 & 10 & 14 & 18 & 30 & 129 & 1019 \\ \bottomrule
\end{tabular}
\end{center}
The script \texttt{paired\_forms.py} verifies the five-reading decoder, the two-unit gap through $N=100\,000$ and sample measurement matrices through $N=175$. It computes the residual rank over $\Q$ and certifies the matching lower bound on the full rank by a nonzero minor modulo 1009. It prints row bases for $N=10$ and $N=14$. The universal bounds are proved in Section~\ref{sec:cubic}. The first two excesses printed by the program are the general polynomial and construction bounds, before applying the finite calculation.

The separate script \texttt{boundary.py} concerns only Appendix~\ref{app}. As a second check it evaluates all arrays directly for sides two through five, without using the restrictions on the first differing row. At side five the $32\,768$ arrays give $26\,752$ distinct formal maps, all distinguished by the three profiles in Appendix~\ref{app}. The external data in \cite{McK} enter only the identification of the finite upper bounds for the triangular array as minima.

\end{document}